\documentclass[10pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=0.94in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,55,120}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,
            urlcolor=linkblue,breaklinks=true]{hyperref}
\hypersetup{pdftitle={Entanglement cost of every two-qubit state},
  pdfauthor={Dehao Lin},
  pdfsubject={Strong superadditivity, additivity and entanglement cost for two-qubit states},
  pdfkeywords={entanglement of formation, concurrence, two-qubit states, entanglement cost},
  pdfcreator={pdfLaTeX from canonical source}}
\newtheorem*{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\title{Entanglement cost of every two-qubit state}
\author{Dehao Lin\\[3pt]
  {\small School of Physics, Sun Yat-sen University, Guangzhou, China}\\[2pt]
  {\small\href{mailto:lindh9@mail2.sysu.edu.cn}{lindh9@mail2.sysu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We establish strong superadditivity of entanglement of formation for arbitrary
finite-dimensional mixed states with a distinguished two-qubit subsystem.
Consequently, entanglement of formation is additive for every two-qubit state
paired with any finite-dimensional bipartite state. The asymptotic Bell-pair
cost of preparing a two-qubit state therefore equals its entanglement of
formation, evaluated by Wootters' formula. The proof combines a balanced
rectangular block-matrix entropy inequality derived from the Schatten--Hanner
inequality with a transverse-correlation bound for concurrence at fixed
marginal eigenaxes.
\end{abstract}

\section{Introduction}

Wootters gave a closed formula for the entanglement of formation of a
two-qubit state \cite{ref1}. Its operational counterpart, the asymptotic
entanglement cost, is the regularized entanglement of formation
\cite{ref3}. Identifying the asymptotic rate with the one-copy formula thus
requires control of tensor powers. Shor linked strong superadditivity of
entanglement of formation to additivity of minimum output entropy
\cite{shor}, and Hastings disproved the latter in general \cite{hastings}.

Exact costs were known for mixtures of two Bell states
\cite{vidal} and, more recently, for all Bell-diagonal two-qubit states
\cite[Theorem~7]{ref5}. Tang et al.\ proved strong superadditivity under a
support condition that, for two qubits, amounts to a product vector in the
kernel of the distinguished marginal \cite[Theorem~4.1]{ref6}. Here we
prove strong superadditivity for every two-qubit marginal, including
full-rank states, with arbitrary finite-dimensional auxiliary systems.

The proof uses the Schatten--Hanner inequality \cite{ref2} to bound the
entropy of a balanced block matrix. A bound on concurrence by transverse
spin correlations supplies the local bases in which the coefficient matrix
of a pure extension is balanced. The
\href{https://github.com/LeoLam233/two-qubit-entanglement-cost}{accompanying Lean 4 development}
formalizes the two bounds and the deductions from them, taking the cited
Schatten--Hanner, Wootters and regularization results as explicit theorem
arguments.

\section{Definitions and result}

We use finite-dimensional Hilbert spaces with ordinary tensor products and
partial traces. Write \(S(\tau)=-\operatorname{Tr}(\tau\log_2\tau)\) for the
von Neumann entropy in bits. For a bipartite state,
\begin{equation*}
E_F(\rho_{A:B})=\inf_{\rho=\sum_jq_j|\psi_j\rangle\langle\psi_j|}
\sum_jq_jS(\operatorname{Tr}_B|\psi_j\rangle\langle\psi_j|).
\end{equation*}

Write \(h_2(t)=-t\log_2t-(1-t)\log_2(1-t)\), with \(0\log0=0\), and
define the increasing function
\begin{equation*}
W(c)=h_2\!\left(\frac{1+\sqrt{1-c^2}}2\right),\qquad 0\le c\le1.
\end{equation*}

For a two-qubit state let \(J=\sigma_y\otimes\sigma_y\) and
\(\widetilde\rho=J\overline{\rho}J\), where the bar is entrywise
conjugation in the computational basis. Let
\(\lambda_1\ge\cdots\ge\lambda_4\) be the square roots of the eigenvalues
of \(\rho\widetilde\rho\). Wootters \cite{ref1} gives a convex-roof
characterization of concurrence and the formulas
\begin{equation*}
C(\rho)=\max(0,\lambda_1-\lambda_2-\lambda_3-\lambda_4),
\qquad E_F(\rho)=W(C(\rho)).
\end{equation*}

\begin{theorem} Let \(A,B\) be qubits and let \(A',B'\) have arbitrary finite dimensions. Every state \(\Omega_{AA'BB'}\) satisfies
\begin{equation}
\boxed{E_F(\Omega_{AA':BB'})\ge E_F(\Omega_{A:B})+E_F(\Omega_{A':B'}).}
\label{eq:1}
\end{equation}

Consequently, for any two-qubit state \(\rho\) and any finite-dimensional bipartite state \(\sigma\),
\begin{equation}
E_F(\rho\otimes\sigma)=E_F(\rho)+E_F(\sigma).
\label{eq:2}
\end{equation}

In particular, for all two-qubit states,
\begin{equation}
\boxed{E_F(\rho^{\otimes n})=nW(C(\rho))\quad\text{for every }n\ge1.}
\label{eq:3}
\end{equation}

The asymptotic entanglement cost of Bell-pair dilution by local operations
and classical communication (LOCC) with vanishing trace-distance error is
therefore
\begin{equation}
\boxed{E_C(\rho)=W(C(\rho)).}
\label{eq:4}
\end{equation}

\end{theorem}

\section{Balanced block entropy}\label{sec:entropy}

\begin{lemma}\label{lem:entropy} Let \(M\) be a complex \(2r\times 2s\) matrix of Frobenius norm one, partitioned into \(r\times s\) blocks \(M_{ij}\). Put \(p_{ij}=\|M_{ij}\|_2^2\), using the Schatten 2 norm. Suppose
\begin{equation*}
p_{00}=p_{11}=x/2,\qquad p_{01}=p_{10}=y/2,\qquad x+y=1.
\end{equation*}

Then
\begin{equation}
S(MM^\dagger)\ge W(|x-y|)+
\sum_{i,j}p_{ij}S(M_{ij}M_{ij}^\dagger/p_{ij}).
\label{eq:5}
\end{equation}

A zero-weight term is defined to be zero.
\end{lemma}

\begin{proof}

The complex Schatten--Hanner inequality
\cite[Corollary~1.1]{ref2} gives, for \(q\ge2\),
\begin{equation}
\|X+Y\|_q^q+\|X-Y\|_q^q
\le(\|X\|_q+\|Y\|_q)^q+|\|X\|_q-\|Y\|_q|^q.
\label{eq:6}
\end{equation}

For rectangular \(X,Y\) of the same size, pad both with zero rows or
columns to obtain square matrices. This preserves the Schatten norms of
\(X\), \(Y\) and \(X\pm Y\).

Set
\begin{equation*}
X=\begin{pmatrix}M_{00}&0\\0&M_{11}\end{pmatrix},\qquad
Y=\begin{pmatrix}0&M_{01}\\M_{10}&0\end{pmatrix}.
\end{equation*}

The matrix \(X-Y\) is obtained from \(M=X+Y\) by changing the signs of the lower block row and right block column. It has the same singular values as \(M\). Thus \eqref{eq:6} becomes
\begin{equation}
2\|M\|_q^q\le(r(q)+s(q))^q+|r(q)-s(q)|^q,
\label{eq:7}
\end{equation}

where \(r(q)=\|X\|_q\), \(s(q)=\|Y\|_q\). Both sides equal 2 at \(q=2\).
If \(x=0\) or \(y=0\), \(M\) is block diagonal or block antidiagonal and
\eqref{eq:5} is the direct-sum entropy identity. In the following take
\(x,y>0\).

Use natural logarithms for the next calculation, writing \(S_e\) and \(W_e=(\ln2)W\). For any fixed nonzero matrix \(Z\), with \(z=\|Z\|_2^2\), differentiation of its singular-value sum gives
\begin{equation}
\left.\frac{d}{dq}\log\|Z\|_q\right|_2
=-\frac14S_e(ZZ^\dagger/z).
\label{eq:8}
\end{equation}

Indeed \(\log\|Z\|_q=q^{-1}\log\sum_k\zeta_k^q\); substituting \(\zeta_k^2=z\mu_k\) in its derivative cancels the \(\log z\) terms. Zero singular values contribute identically zero.

Let \(S_X=S_e(XX^\dagger/x)\), \(S_Y=S_e(YY^\dagger/y)\). At \(q=2\),
\(r=\sqrt{x}\), \(s=\sqrt{y}\), \(r'=-rS_X/4\), and \(s'=-sS_Y/4\).
If \(x=y\), then \(|r(q)-s(q)|=O(|q-2|)\), so its \(q\)th power has
zero right derivative at~2. The derivative of the left side of
\eqref{eq:7} is \(-S_e(MM^\dagger)\). The right derivative of the right
side is
\begin{equation}
\begin{aligned}
& (r+s)^2\log(r+s)+(r-s)^2\log|r-s|-xS_X-yS_Y\\
&=\ln2-W_e(|x-y|)-xS_X-yS_Y.
\end{aligned}
\label{eq:9}
\end{equation}

Equality at 2 in \eqref{eq:7} gives the same inequality for the right derivatives. Rearranging yields
\begin{equation}
S_e(MM^\dagger)\ge W_e(|x-y|)+xS_X+yS_Y-\ln2.
\label{eq:10}
\end{equation}

The block-diagonal entropy formula and the assumed weights give
\begin{equation}
xS_X+yS_Y=\ln2+\sum_{ij}p_{ij}S_e(M_{ij}M_{ij}^\dagger/p_{ij}).
\label{eq:11}
\end{equation}

Substitution and division by \(\ln2\) prove \eqref{eq:5}. Zero-weight
blocks contribute zero in the direct-sum formula.

For general weights, write \(x=p_{00}+p_{11}\) and \(y=p_{01}+p_{10}\).
The same argument gives
\begin{equation}
\begin{aligned}
S(MM^\dagger)&\ge W(|x-y|)+\sum p_{ij}S(M_{ij}M_{ij}^\dagger/p_{ij})
\\
&\quad{}+H(p_{00},p_{01},p_{10},p_{11})-h_2(x)-1.
\end{aligned}
\label{eq:12}
\end{equation}

The final three terms cancel for balanced weights.
\end{proof}

\section{Transverse spin correlations bound concurrence}

Write the Bloch decomposition
\begin{equation*}
\rho=\frac14\left(I\otimes I+a\cdot\sigma\otimes I+I\otimes b\cdot\sigma
+\sum_{ij}T_{ij}\sigma_i\otimes\sigma_j\right).
\end{equation*}

Choose any unit axes \(n,m\) for which \(a\) is parallel to \(n\) and \(b\) is parallel to \(m\). If a Bloch vector is zero, its axis may be chosen arbitrarily. Let \(U=n^\perp\), \(V=m^\perp\), each a fixed two-dimensional real plane, and define
\begin{equation*}
k_{n,m}(\rho)=\max_{u\in U,v\in V,\ |u|=|v|=1}|u^TTv|.
\end{equation*}

\begin{lemma}\label{lem:concurrence} For every two-qubit state and every such choice of axes,
\begin{equation}
\boxed{C(\rho)\le k_{n,m}(\rho).}
\label{eq:13}
\end{equation}

\end{lemma}

\subsection{Rank at most two}

\begin{proof}

A two-dimensional complex subspace of \(\mathbb C^2\otimes\mathbb C^2\) contains a product vector: represent two independent vectors as 2-by-2 matrices; the homogeneous quadratic determinant of their linear combination has a projective complex root. The corresponding nonzero matrix has rank one. A rank-at-most-two state therefore has a product vector in its kernel. Local unitaries put that vector at \(|01\rangle\).

In this basis the 01 row and column vanish. Factor the state as \(ZZ^\dagger\) with two columns (pad a rank-one factor with a zero column). A unitary on these columns makes the 00 row equal to \((L,0)\), \(L\ge0\). If \(L=0\), the state is supported on \(|1\rangle_A\otimes\mathbb C^2_B\), so its concurrence is zero and \eqref{eq:13} is immediate. Otherwise the two local relative phases and the remaining second-column phase put the factor in the form
\begin{equation}
Z=\begin{pmatrix}L&0\\0&0\\u+iv&s\\t&r\end{pmatrix},
\qquad L,s,t,r\ge0,\quad u,v\in\mathbb R.
\label{eq:14}
\end{equation}

The phases of \(s,t,r\) change by \(\alpha+\gamma\), \(\alpha+\beta\), \(\alpha+\beta+\gamma\), respectively. These independent combinations make the nonzero entries nonnegative, in agreement with the three-qubit canonical purification form \cite{ref4}.

Temporarily leave the trace unnormalized:
\begin{equation*}
N=L^2+u^2+v^2+s^2+t^2+r^2,\qquad c=2Lt.
\end{equation*}

The two potentially nonzero spin-flip roots are the singular values of
\begin{equation}
Z^TJZ=\begin{pmatrix}-c&-Lr\\-Lr&0\end{pmatrix}.
\label{eq:15}
\end{equation}

This follows by the equality of the nonzero spectra of \(AB\) and \(BA\), applied to \(ZZ^\dagger J\overline Z Z^TJ\). The singular-value difference of \eqref{eq:15} is \(c\). Thus \(C(ZZ^\dagger/N)=c/N\).

Direct Pauli traces of \(ZZ^\dagger\) give the unnormalized vectors
\begin{equation}
a=(2Lu,2Lv,2L^2-N),\qquad
b=(2(tu+sr),-2tv,N-2(t^2+r^2)),
\label{eq:16}
\end{equation}

and
\begin{equation}
\begin{aligned}
T&=\begin{pmatrix}
c&0&a_x\\0&-c&a_y\\-b_x&-b_y&2(L^2+t^2+r^2)-N
\end{pmatrix}\\
&=D+a e_z^T-e_z b^T,
\quad D=\operatorname{diag}(c,-c,N).
\end{aligned}
\label{eq:17}
\end{equation}

For \(u_0\in U\), \(v_0\in V\), both correction terms vanish, even when a Bloch vector is zero:
\begin{equation}
u_0^TTv_0=u_0^TDv_0.
\label{eq:18}
\end{equation}

If \(c=0\), the claim is immediate. Otherwise \(D\) is invertible, and the two planes \(V\) and \(D^{-1}U\) in \(\mathbb R^3\) intersect nontrivially. Pick a unit vector \(v_0\) in their intersection and set \(u_0=Dv_0/\|Dv_0\|\). Since
\begin{equation*}
N\ge L^2+t^2\ge2Lt=c,
\end{equation*}

the least singular value of \(D\) is \(c\), so
\begin{equation}
u_0^TTv_0=\|Dv_0\|\ge c.
\label{eq:19}
\end{equation}

Dividing by \(N\) proves the lemma for every rank-at-most-two state. Transporting the prescribed axes through the local rotations preserves every admissible marginal eigenaxis choice.

\subsection{Extension to all ranks}

Work in the chosen local marginal eigenbases, and set \(w=\rho_{00,11}\), \(z=\rho_{01,10}\). Direct evaluation of the 2-by-2 transverse correlation matrix gives
\begin{equation}
k_{n,m}(\rho)=2(|w|+|z|).
\label{eq:20}
\end{equation}

Independent local diagonal phases make \(w,z\ge0\) and act as orthogonal rotations within \(U,V\). In this gauge the transverse matrix is \(\operatorname{diag}(2(w+z),2(z-w))\).

Consider the compact convex set \(\mathcal F\) of density matrices whose local marginals are diagonal in these fixed bases, whose \(w,z\) are real, and for which \(w,z\ge0\). There are seven real affine equality constraints: trace one, four local off-diagonal marginal conditions, and two imaginary anti-diagonal conditions.

Suppose an extreme point in \(\mathcal F\) has rank \(q\ge3\) and at least one of \(w,z\) positive. Hermitian perturbations supported on its range have \(q^2\ge9\) real parameters. At most one nonnegativity constraint is active. Thus at most eight homogeneous linear conditions constrain such perturbations, leaving a nonzero perturbation \(H\). For sufficiently small \(\epsilon>0\), both \(\rho\pm\epsilon H\) remain positive on the support, preserve all equalities and active constraints, and preserve the inactive strict signs. They are distinct points of \(\mathcal F\), contradicting extremality. Therefore every extreme point has rank at most two or satisfies \(w=z=0\).

On the zero face, diagonal marginals give
\begin{equation}
\rho=\begin{pmatrix}
\alpha&x&y&0\\x^*&\beta&0&-y\\y^*&0&\gamma&-x\\0&-y^*&-x^*&\delta
\end{pmatrix}.
\label{eq:21}
\end{equation}

Independent local diagonal phases make \(x,y\) real. For a real state, \(R=\sqrt\rho J\sqrt\rho\) is real symmetric and the Wootters roots are the absolute values of its eigenvalues \(\mu_j\), because \(\sqrt\rho\widetilde\rho\sqrt\rho=R^2\). The triangle inequality gives
\begin{equation}
C(\rho)=\max(0,2\max_j|\mu_j|-\sum_j|\mu_j|)
\le\left|\sum_j\mu_j\right|=|\operatorname{Tr}(\rho J)|=0.
\label{eq:22}
\end{equation}

Thus the zero face has zero concurrence.

Every member of a compact finite-dimensional convex set is a convex combination of its extreme points. On \(\mathcal F\), concurrence is convex and \(2(w+z)\) is linear. Applying the rank-at-most-two bound and the zero-face result to such a decomposition gives
\begin{equation*}
C(\rho)\le\sum_jp_jC(\rho_j)\le\sum_j2p_j(w_j+z_j)=2(w+z)=k_{n,m}(\rho).
\end{equation*}

Lemma~\ref{lem:concurrence} follows at every rank, including degenerate marginal spectra. \end{proof}

\section{Strong superadditivity and entanglement cost}

\begin{proof}[Proof of the theorem]
Let \(|\Psi\rangle\) be any pure state of \(AA'BB'\), and let \(\rho_{AB}\) be its two-qubit marginal. Choose axes \(n,m\) as in Lemma~\ref{lem:concurrence}. The unit spheres in the two planes are compact, so there are maximizing transverse vectors \(u,v\). Reversing one sign if necessary gives
\begin{equation*}
\kappa=u^TTv=k_{n,m}(\rho_{AB})\ge C(\rho_{AB})\ge0.
\end{equation*}

Expand the qubits in the eigenbases of \(u\cdot\sigma\) and \(v\cdot\sigma\). Because \(u\cdot a=v\cdot b=0\), the local measurement distributions are both uniform. The four joint probabilities are exactly
\begin{equation}
p_{00}=p_{11}=\frac{1+\kappa}4,\qquad
p_{01}=p_{10}=\frac{1-\kappa}4.
\label{eq:23}
\end{equation}

Across \(AA':BB'\), the coefficient matrix of \(|\Psi\rangle\) has four \(A'\)-by-\(B'\) blocks with these squared norms. Let \(|\phi_{ij}\rangle\) be the corresponding normalized nonzero block vectors. Lemma~\ref{lem:entropy} and monotonicity of \(W\) give
\begin{equation}
\begin{aligned}
S(\Psi_{AA'})&\ge W(\kappa)+\sum_{ij}p_{ij}S(\phi_{ij,A'})\\
&\ge E_F(\rho_{AB})+\sum_{ij}p_{ij}S(\phi_{ij,A'}).
\end{aligned}
\label{eq:24}
\end{equation}

Tracing out \(AB\) shows
\begin{equation*}
\rho_{A'B'}=\sum_{ij}p_{ij}|\phi_{ij}\rangle\langle\phi_{ij}|.
\end{equation*}

The definition of the convex roof therefore yields
\begin{equation}
S(\Psi_{AA'})\ge E_F(\rho_{AB})+E_F(\rho_{A'B'}).
\label{eq:25}
\end{equation}

Take any pure decomposition \(\Omega=\sum_\ell q_\ell|\Psi_\ell\rangle\langle\Psi_\ell|\). Apply \eqref{eq:25} to each vector. The measurement axes may depend on \(\ell\), since the right-hand side contains only intrinsic marginal entanglement measures. Convexity gives
\begin{equation*}
\sum_\ell q_\ell S(\Psi_{\ell,AA'})
\ge\sum_\ell q_\ell\{E_F(\rho^\ell_{AB})+E_F(\rho^\ell_{A'B'})\}
\ge E_F(\Omega_{AB})+E_F(\Omega_{A'B'}).
\end{equation*}

Taking the infimum over the pure-state decompositions proves \eqref{eq:1}.

For \(\Omega=\rho\otimes\sigma\), \eqref{eq:1} gives the lower bound in
\eqref{eq:2}. Products of arbitrarily close-to-optimal ensembles give the
upper bound. Iterating \eqref{eq:2} proves \eqref{eq:3}. The operational
regularization theorem \cite{ref3},
\begin{equation*}
E_C(\rho)=\lim_{n\to\infty}\frac{E_F(\rho^{\otimes n})}{n},
\end{equation*}

then gives \eqref{eq:4}. The dimension-independent fidelity and
trace-distance bounds \cite{fuchs} make vanishing Bures error equivalent
to vanishing trace-distance error in this regularization
\cite[Eq.~(25)]{ref3}.
\end{proof}

\end{document}